\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={requirebuzz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[1]
\author{requirebuzz}
\date{}

\title{Which cut-and-project schemes are rectifiable\\ for every regular window?}
\begin{document}
\maketitle
\begin{abstract}
Fix a Euclidean cut-and-project scheme with physical dimension $d$ and
internal dimension $k\ge 1$. All its regular windows give sets bi-Lipschitz
equivalent to lattices if and only if the subgroup of physical periods
has rank $d-1$. Otherwise every open ball in internal space contains a
regular window producing a nonrectifiable set. Its boundary avoids the
internal projection of the lattice and lies in a countable union of
spheres together with one point. For $k\ge2$ its interior can be connected.
The proof encodes finite tests for stretching by interpolating at finitely
many internal coordinates, keeping the cut fixed throughout.
\end{abstract}

\section{A criterion for a fixed cut}

Let $\Gamma$ be a full lattice in $E\times H=\R^d\times\R^k$, where
$d,k\ge 1$. Write $\gamma=(x_\gamma,y_\gamma)$, assume that
$\gamma\mapsto x_\gamma$ is injective on $\Gamma$, and suppose that
$Y=\{y_\gamma:\gamma\in\Gamma\}$ is dense in $H$. Put
\[
 P=\{x:(x,0)\in\Gamma\},\qquad r=\rank P,\qquad h=d-r.
\]
A \emph{regular window} is a compact set $W\subset H$ with nonempty
interior such that $W=\overline{\intr W}$ and $|\partial W|=0$.
We use $|\cdot|$ for Euclidean volume or norm, as appropriate. Write
\[
 \Lambda(W)=\{x_\gamma:\gamma\in\Gamma,\ y_\gamma\in W\}.
\]
A set is \emph{rectifiable} if it is bi-Lipschitz equivalent to $\Z^d$,
or equivalently to some full lattice in $E$. We say that a map is
$L$-bi-Lipschitz if its distance ratios lie in $[1/L,L]$.

\begin{theorem}\label{main}
For the fixed scheme above, $h\ge1$. Every regular window gives a
rectifiable set if and only if $h=1$. If $h\ge2$, then inside any
prescribed open ball of $H$ there is a regular window $W$ with
$\Lambda(W)$ nonrectifiable, $\partial W\cap Y=\varnothing$, and
$\partial W$ contained in a countable union of $(k-1)$-spheres and one
point. If $k\ge2$, the window can also have connected interior.
\end{theorem}

Haynes \cite[Theorems 1 and 3]{H} constructed a planar counterexample
with one internal coordinate, choosing a totally irrational plane and a
window with countable boundary. The example does not persist for all
window shapes: in the planar graph model with slopes not both rational,
finite unions of bounded intervals of positive total length give
rectifiable sets \cite[Theorem 29]{HI}. Coronel \cite[Main Theorem]{C}
treats nondegenerate compact intervals in codimension one in arbitrary
physical dimension. Our quantifier is different: the scheme is given,
and the window may vary. We make no claim of nonrectifiability for
convex or smoothly bounded windows.

We give the finite stretching argument in all physical dimensions,
following the planar argument of \cite[Lemma 5 and Proposition 7]{H}.
The test will use a pattern depending on only two physical coordinates.
When $h\ge2$ these can be chosen so that the pattern is constant on
each coset of $P$. This makes every finite labeling arising from the
pattern consistent at repeated internal coordinates.

\section{Counting and the case of one active direction}

The subgroup $P$ is discrete, so $r=\dim\operatorname{span}_{\R} P\le d$.
If $r=d$, the finitely generated torsion-free group $Y$, a quotient of
$\Gamma$ with kernel of rank $d$, has rank $k$. Its $k$ generators must
span $H$ by density and hence form a real basis. Their integer span is
discrete, a contradiction.

For any bounded internal set $A$, the set $\Lambda(A)$ is uniformly
discrete: differences with physical length at most one have internal
coordinate in $A-A$, leaving only finitely many lattice differences.
Injectivity excludes zero physical length for every nonzero difference.
In particular, unit physical boxes contain uniformly bounded counts.

\begin{lemma}\label{equid}
For bounded $A\subset H$ with null boundary and axis-parallel physical
boxes $B$ whose shortest side tends to infinity,
\[
 \frac{\#(\Lambda(A)\cap B)}{|B|}
       \longrightarrow \frac{|A|}{\covol\Gamma}
\]
uniformly in the position of $B$.
\end{lemma}
\begin{proof}
Choose $\phi\in C_c(E)$ nonnegative with integral one, and
$g\in C_c(H)$. Periodize $\phi\otimes g$ over $\Gamma$ to obtain a
continuous function on the quotient torus with normalized integral
$\int g/\covol\Gamma$. Its averages along $(-x,0)$ for $x\in B$
converge to this value uniformly in the starting point. Indeed, a torus
character trivial on $E$ would give an internal character trivial on
the dense subgroup $Y$. Thus each nonconstant character averages to
zero in the limit, by integrating in a coordinate with nonzero
frequency. Uniform approximation by trigonometric polynomials suffices.

Starting at the origin, the integral over $B$ is
$\sum_{\gamma}g(y_\gamma)\int_B\phi(x_\gamma-x)\,dx$.
Replacing the integral by $\ind_B(x_\gamma)$ costs $o(|B|)$: only
a fixed-width boundary strip matters, covered by $O(|B|/\ell)$ unit
boxes for shortest side $\ell$ large. Use the uniform count bound for
$\supp g$. Sandwich $\ind_A$ between continuous compactly supported
functions with arbitrarily small integral difference to finish.
\end{proof}

In particular every regular window yields a Delone set: relative
denseness follows by applying Lemma~\ref{equid} to an interior ball.
Physical invertible linear changes preserve all the hypotheses and
rectifiability, and Lemma~\ref{equid} holds in the new coordinates with
the corresponding covolume.

Suppose $h=1$. Following the strip idea in \cite[Proposition 2.4]{C},
choose physical coordinates with $P=\{0\}\times\Z^{d-1}$. Enumerate
the representatives in $\R\times[0,1)^{d-1}$ as $u_j=(s_j,t_j)$,
$j\in\Z$, in order of increasing $s_j$, breaking ties arbitrarily.
There are finitely many representatives in every bounded strip segment.
Relative denseness and periodicity give representatives in both directions
with bounded successive gaps in $s$. Packing bounds give at most $C(T+1)$
representatives over an interval of length $T$. Consequently for a
fixed $C'$,
\[
 |s_i-s_j|\le C'|i-j|,\qquad |i-j|\le C'(|s_i-s_j|+1).
\]
The bijection $u_j+(0,n)\mapsto(j,n)$ is bi-Lipschitz: the bounded
$t_j$ give distance comparisons up to additive constants, absorbed
by uniform separation on each side. This includes $d=1$.

\section{A finite stretching test}\label{stretch}

For $d\ge2$, divide $[0,1]\times[0,1/N]^{d-1}$ into $N$ consecutive
closed cubes $S_i$ of side $\sigma=1/N$, with disjoint interiors.
Mark the points of mesh $\sigma/M$ in every coordinate. A row consists
of the marks with given last $d-1$ coordinates.

\begin{lemma}\label{row}
Given $L\ge1$, $c>0$ and $d\ge2$, there exist an integer $M\ge2$,
$\beta>0$ and $N_0$ such that for all $N\ge N_0$ the following holds.
If an $L$-bi-Lipschitz homeomorphism $f:\R^d\to\R^d$ satisfies
\[
 \big|\,|f(S_{i+1})|-|f(S_i)|\,\big|\ge c\sigma^d\quad (1\le i<N),
\]
then some consecutive marks $a,b$ of one row satisfy
\[
 |f(b)-f(a)|/|b-a|\ge(1+\beta)|f(e_1)-f(0)|.
\]
\end{lemma}
\begin{proof}
Rotate the target so $f(e_1)-f(0)=z e_1$, $1/L\le z\le L$.
Suppose the conclusion fails, so every segment between marks in a row
stretches by at most $(1+\beta)z$, by subdivision. For a mark $x\in S_i$,
$i<N$, put $v=f(x+\sigma e_1)-f(x)$ and call this step bad if
$v_1\le(1-\lambda)z\sigma$, for $0<\lambda<1/2$ to be chosen.

If every $S_i$, $i<N$, contains a bad step starting at a mark, take one
per cube and group by row and parity of $i$. Some group contains
$t\ge(N-1)/(2D)$ such steps, $D=(M+1)^{d-1}$. Their interiors are
disjoint along the row. Summing first components there, and allowing
$2L\sqrt{d-1}/N$ for the transverse endpoint displacements, gives
\[
 z\le z\big(1+\beta-(\lambda+\beta)t/N\big)+2L\sqrt{d-1}/N.
\]
This is impossible for $\beta=\lambda/(32D)$ and $N$ large:
$(\lambda+\beta)t/N\ge\lambda/(4D)$ whereas
$\beta+2L^2\sqrt{d-1}/N<\lambda/(4D)$.

Thus all steps from the marks of some $S_i$ are good. Squaring the
norm and using $|v|\le(1+\beta)z\sigma$ gives
$|v-z\sigma e_1|\le 3L\sqrt{\lambda}\,\sigma$. By approximation at the
nearest mark, for every $x\in S_i$,
\[
 |f(x+\sigma e_1)-f(x)-z\sigma e_1|
 \le \theta\sigma,\qquad \theta=3L\sqrt{\lambda}+L\sqrt d/M.
\]
The sets $f(S_i)+z\sigma e_1$ and $f(S_{i+1})$ are within Hausdorff
distance $\theta\sigma$. Each one-sided difference is within this
distance of the other boundary, since a nearest point to an exterior
point lies on the boundary. Pull each such neighborhood back by the
respective global homeomorphism. The inverse is $L$-Lipschitz and the
forward map increases volume by at most $L^d$, so the volume of their
symmetric difference is at most
\[
 2L^d\sigma^d\big[(1+2L\theta)^d-(1-2L\theta)_+^d\big].
\]
Choose $\lambda$ sufficiently small, then $M$ sufficiently large that
this is less than $c\sigma^d$, and then choose $\beta,N_0$ as above.
This contradicts the volume gap.
\end{proof}

Choose even $N\ge\max(N_0,1000)$ and $J$ with $(1+\beta)^J>L^2$.
Starting with the unit segment from $0$ to $e_1$, build the marked
array just described. At every step take \emph{all} consecutive pairs
in all rows as base segments for copies of the next array. Use positive
transverse directions, rescaling by the base length. Stop after $J$
levels. There is no global $L$-bi-Lipschitz homeomorphism satisfying
the indicated volume gaps at all levels, with each gap scaled by
the cube volume. Otherwise Lemma~\ref{row} selects a branch whose
stretch starts at least at $1/L$ and is multiplied by at least
$1+\beta$ in each of $J$ steps, exceeding $L$.

\begin{lemma}\label{discrete}
Given also $b>0$, there is $s_*>0$ such that the following holds.
Scale the entire finite array by $s\ge s_*$. If a locally finite
$\Lambda\subset\R^d$ has covering radius at most $b$ and
\[
 \big|\#(\Lambda\cap S)-\#(\Lambda\cap S')\big|\ge c |S|
\]
for all consecutive cubes in each resulting array, then there is no
$L$-bi-Lipschitz bijection $\Lambda\to\Z^d$.
\end{lemma}
\begin{proof}
Otherwise take examples at $s_n\to\infty$ and normalize the bijections
by a target lattice translation to send a point of norm at most $b$
to zero. Rescale both sides by $1/s_n$. The new domains
$X_n=s_n^{-1}\Lambda_n$ and targets $Z_n=s_n^{-1}\Z^d$ have covering
radii tending to zero. Extend each coordinate of each map and inverse
separately by the formula $\inf_v(u(v)+L|x-v|)$ for a scalar function
$u$. The resulting maps have Lipschitz constant at most $\sqrt d L$
and are locally uniformly bounded by normalization. A common subsequence
converges locally uniformly in both directions. Approximate any pair
of points by domain points to recover the original Lipschitz bound
$L$ for each limit. Approximating a point and then passing to the limit
in both compositions shows that the limits are mutual inverses $f,f^{-1}$.

For an unscaled closed cube $S$, let $S^{-\eta}$ be its closed inner
cube with faces inset by $\eta>0$. For large $n$, every point of
$Z_n\cap f(S^{-\eta})$ has inverse in $S$, by convergence of the inverse
maps. All images of $X_n\cap S$ lie within $\eta$ of $f(S)$.
The images under $f$ of cube boundaries have measure zero by
Lipschitz continuity. Thus the lower bound by grid counting tends,
after multiplication by $s_n^{-d}$, to $|f(S^{-\eta})|$. For the upper
bound, attach disjoint half-open grid cells of side $1/s_n$ to the image
points. Their union lies in the $2\eta$-neighborhood of $f(S)$ for large
$n$. Letting $\eta\downarrow0$ yields
$s_n^{-d}\#(\Lambda_n\cap s_n S)\to |f(S)|$.
This forces all the forbidden volume gaps for $f$.
\end{proof}

\section{A pattern invariant under physical periods}

Suppose $h\ge2$. Change physical coordinates so that $P$ is contained
in the last $r$ directions. The first two coordinates will encode the
whole test. For scale $s$ write
\[
 \ell_j=s(NM)^{1-j},\qquad \sigma_j=\ell_j/N
\]
for the base and cube side at level $j$. Every base starts in
$\ell_j\Z^d$, by induction on the mesh. In particular, as $N$ is even,
$\lfloor x_1/\sigma_j\rfloor$ is odd in the interior of the even-numbered
cubes of every level-$j$ array, numbering from one. Define
\[
 \begin{split}
 T_j&=\{x:\lfloor x_1/\sigma_j\rfloor\text{ is odd}\},\\
 B_j&=\{x:\dist(x_2,\ell_{j+1}\Z)\le2\sigma_{j+1}\}\quad (j<J),
 \qquad B_J=\varnothing,\\
 E_*&=\bigcup_{j=1}^J\left[\left(\bigcap_{i<j}B_i\right)\cap
                     (T_j\setminus B_j)\right].
 \end{split}
\]
In particular $E_*+P=E_*$. Every level-$j$ cube lies in $B_i$ for
$i<j$: its second coordinate differs from a level-$i$ marked row by at
most $\sigma_{i+1}+\cdots+\sigma_j<2\sigma_{i+1}$. Off $B_j$ the
pattern there is consequently $T_j$.

On a level-$j$ cube $S$, the pattern differs from the constant
even-cube label only inside a union of boxes whose volumes sum to at
most $0.05|S|$. Indeed use the two end strips of width $0.02\sigma_j$
in the first direction. If $j<J$, also cover $B_j\cap S$ by at most
$M+1$ slabs centered at levels in $\ell_{j+1}\Z$, with half-width
$3\sigma_{j+1}$ and clipped to $S$. The second-coordinate endpoints
of $S$ are multiples of $\ell_{j+1}$, so the total relative volume
of these slabs is at most $6(M+1)/(NM)\le9/N$.
For this fixed finite test all the covering boxes have shortest side
tending to infinity with $s$.

\section{Interpolation and the final window}

Let $U$ be the prescribed open internal ball. We specify disjoint
regions $A_n$ tending to a single point $p$ and an optional background
ball $B_0$. All lie in a fixed compact subset of $U$. The \emph{carrier}
for stage $n$ is $C_n=A_n\setminus\overline{B_0}$. It has positive
measure and null boundary. There are closed balls $I_{n+1}$ about $p$
containing all later $\overline{A_m}$, $m>n$, such that
\[
 |I_{n+1}|\le |C_n|/100 .
\]
Take $I_1$ a sufficiently small closed ball about $p$ in $U$. Require
$\overline{A_n}\subset\intr I_n\setminus\{p\}$ and choose $I_{n+1}$
disjoint from $\overline{A_n}$, with radius at most half that of $I_n$.

For $k=1$ take $B_0=\varnothing$, $p\notin Y$ and arbitrary nonempty
open balls $A_n$ satisfying these containments. For $k\ge2$ take an
open ball $B_0$ compactly contained in $U$, choosing its radius so
$\partial B_0\cap Y=\varnothing$, possible by countability. Fix
$p\in\partial B_0$. Center $A_n$ at a point of $\partial B_0$ different
from $p$ and inside $\intr I_n$, with small enough positive radius.
Such points exist since $k\ge2$. Now $A_n\cap B_0$ and $C_n$ are both
nonempty open sets. In either construction we choose $I_{n+1}$ only
after $C_n$ is known.

\paragraph{One stage.}
Suppose finite unions of open balls $U_m$, $\overline{U_m}\subset A_m$,
are fixed for $m<n$. Let
\[
 U_{\rm old}=B_0\cup\bigcup_{m<n}U_m,\qquad
 a=|C_n|/\covol\Gamma,\qquad c=a/2.
\]
Use the test with $L=b=n$ and this $c$. First fix the array parameters,
then take $s\ge s_*$ large enough that the count errors in
Lemma~\ref{equid} for $U_{\rm old},C_n,I_{n+1}$ are at most $0.01a$
times the box volume on all test cubes and all covering boxes.
All three internal sets are fixed before choosing the scale.

Look at lattice points whose physical coordinates lie in the union of
the test cubes and whose internal coordinates lie in $C_n$. There are
only finitely many. Mark an internal coordinate as selected if its
physical coordinate belongs to $E_*$, and rejected otherwise. This is
well-defined: equal internal coordinates give a difference in $P$ in
physical space. We now build $U_n$ within $A_n$ containing the selected
points and avoiding the rejected ones even in its closure.

When $k=1$, use a small open ball around each selected point. When
$k\ge2$, join each selected point to one fixed point in $A_n\cap B_0$
by a polygonal path inside $A_n$ avoiding all rejected points. This
is possible since a ball minus finitely many points is polygonally
connected in these dimensions: an intermediate vertex can avoid the
finitely many lines through an endpoint and a rejected point. Cover
the compact paths by finitely many open balls centered on them with
closures in $A_n$ missing all rejected points. In both cases choose
radii with spheres avoiding $Y$, using countability before taking a
finite subcover. The union of these balls is $U_n$; each component in
the path construction meets $B_0$. The interpolation concerns only a
finite set, not the volume of $U_n$.

\paragraph{Simultaneous validity.}
Set $O=B_0\cup\bigcup_{n\ge1}U_n$ and $W=\overline O$. Away from $p$
the union is locally finite, so $\overline O\setminus O$ lies in
the countable union of the constituent spheres and $\{p\}$, disjoint
from $Y$. Thus $\Lambda(W)=\Lambda(O)$ and the boundary is null.
For a test cube $S$ at stage $n$, the count from $U_{\rm old}$ is
$|S|(|U_{\rm old}|/\covol\Gamma\pm0.01a)$, while the additional count
from all later stages is between zero and $0.02a|S|$ by $I_{n+1}$.
The new contribution at stage $n$, excluding $U_{\rm old}$, is
exactly the count from $C_n$ with physical label one: outside $B_0$
the earlier stages are disjoint from $A_n$, and no internal coordinate
lies on $\partial B_0$. Thus for $\delta_S$ the even-cube indicator
the discrepancy from $\delta_S a|S|$ is bounded by
\[
  (0.01+1.01\cdot0.05)a|S|<0.065a|S|.
\]
In particular there are selected points at every stage. The final
difference on consecutive cubes is at least
$(1-2\cdot0.065-2\cdot0.01-0.02)a|S|>c|S|$.

The window is regular since $O$ is open and nonempty and
$\overline{\intr W}=W$. When $k\ge2$, $O$ is connected and dense in
$\intr W$, hence the latter is connected. If there were a bi-Lipschitz
bijection to $\Z^d$, choose $n$ above both its bi-Lipschitz constant
and the finite covering radius of $\Lambda(W)$. Stage $n$ contradicts
Lemma~\ref{discrete}, proving Theorem~\ref{main}. The uniform density
in Lemma~\ref{equid} still holds for this window: the scale-specific
gaps used in the construction need not stay bounded away from zero.

\noindent AI tools used: ChatGPT
\end{document}